\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=24mm,bottom=23mm,headheight=22pt,headsep=10pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo,graphicx,booktabs,xcolor,fancyhdr,microtype}
\usepackage[scaled=.91]{helvet}
\usepackage{courier}
\usepackage{hyperref}
\pdftrailerid{}
\definecolor{ink}{HTML}{102F48}
\definecolor{pine}{HTML}{006B64}
\definecolor{slate}{HTML}{40596C}
\newcommand{\AuthorName}{Adam Taheri}
\newcommand{\AuthorORCID}{0009-0004-2039-7655}
\newcommand{\PaperTitle}{A 5-connected planar counterexample to the Albertson--Berman conjecture}
\hypersetup{pdfauthor={\AuthorName},pdftitle={\PaperTitle},
  pdfsubject={Induced forests in 5-connected planar triangulations},pdfcreator={LaTeX},
  pdfproducer={pdfTeX},colorlinks=true,urlcolor=pine,linkcolor=pine,citecolor=pine}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{pine}\leaders\hrule height \headrulewidth\hfill}}
\newcommand{\sect}[2]{\par\noindent{\color{ink}\LARGE\bfseries #1\enspace #2}\par\vspace{.15em}}
\newcommand{\sub}[1]{\par\addvspace{.65em}\noindent{\large\sffamily\bfseries\color{pine}#1}\par\nobreak}
\newcommand{\tagline}[1]{{\sffamily\bfseries\color{pine}#1}\enspace}
\newcommand{\fig}[4]{\par\nobreak\begingroup\centering\includegraphics[width=#1\linewidth]{#2.pdf}\par\endgroup
  \vspace{-.25em}\noindent{\small\sffamily\color{slate}\textbf{Figure #3.}\enspace #4\par}\nobreak}
\newcommand{\ed}{\text{--}}
\newcommand{\qed}{\unskip\nobreak\hfill\ensuremath{\square}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\bib}[2]{\par\hangindent=2.35em\noindent\makebox[2.35em][l]{[#1]}#2}
\begin{document}
\thispagestyle{plain}
{\centering\color{ink}\fontsize{21}{25}\selectfont\bfseries
 A 5-connected planar counterexample to the\\
 Albertson--Berman conjecture\par}
\vspace{.3em}
{\centering\large\AuthorName\quad
 \small\sffamily\href{https://orcid.org/\AuthorORCID}{ORCID \AuthorORCID}\par}
\vspace{.45em}
\tagline{Abstract}
We construct a simple plane triangulation on 267 vertices that stays connected
after deletion of any set of at most four vertices and has maximum induced forest order 133.
This answers Problem~5.2 of Cames van Batenburg, Goedgebeur and Jooken.
We use a disk with two nonadjacent terminals. An induced forest containing
both terminals and attaining the local bound on the other vertices must
join the terminals. Two copies between the same poles then force a loss
of at least one vertex if both poles are selected.

\tagline{The question}
Write $a(G)$ for the largest size of a set inducing a forest in $G$.
Albertson and Berman [1] conjectured that $2a(G)\ge |V(G)|$ for every
simple planar graph. Jung [2] and Makarov [3] independently disproved
this conjecture. Jung [2, Section~7, Question~2] asked whether it can fail for
4-connected planar graphs. Cames van Batenburg, Goedgebeur and Jooken [4] gave a 41-vertex
counterexample with vertex connectivity four and edge connectivity five.
Their Problem~5.2 asks for a 5-vertex-connected counterexample, meaning one
of order at least six that remains connected after deleting any set of at most
four vertices.

\tagline{Theorem}
There exists a simple 5-vertex-connected plane triangulation $G$ with
$267$ vertices and $a(G)=133$. In particular, $2a(G)=266<267$.

\sub{How two copies force a cycle}
Figure~4 of Cames van Batenburg, Goedgebeur and Jooken [4, p.~7] shows
two induced copies of their gadget $Q$ with the edge $xy$ deleted. These
copies share only $x,y$. We deduce the following from their profiles [4, p.~5].

An induced forest in $Q$ avoiding $x,y$ has at most six vertices, and one
containing both has at most seven. Thus a forest induced in $Q-xy$ can
contain at most six vertices besides $x,y$. Suppose it contains six such
vertices and both terminals. If the terminals were in different components,
restoring $xy$ would give an induced forest of order eight in $Q$. So the
forest contains an $x$--$y$ path. If both copies contributed six other vertices with $x,y$ present, their
internally disjoint paths would form a cycle.

There is a difficulty at vertex connectivity five. In $Q$ the two common
neighbors of $x,y$ are nonadjacent [4, p.~4]. Together with $x,y$ they
induce a four-cycle in $Q-xy$. In a plane triangulation an induced four-cycle
has vertices on both sides, since triangulating an empty side would require
a diagonal. Deleting its four vertices therefore disconnects the graph.

\sub{The construction}
Makarov [3, Lemma~1 and Figure~1] attaches one gadget along each edge
of a triangle, retaining the triangle edges. Jung's revised paper [5, Theorem~3.1] gives a related
transfer law for induced forest order when decorating retained edges
of a base graph.

We use three poles with no edges between them. Between each pair we
place two copies of a connector with a pentagonal boundary. The connector
allows at most 22 vertices besides the poles and forces a path at equality
when both poles are present. Its boundary permits us to triangulate the
whole graph while keeping every triangle facial and excluding induced
four-cycles.

Sections~1--3 build the connector from two 22-vertex disks and prove the
path property. Section~4 assembles the graph and proves the exact forest
bound. Section~5 excludes vertex cuts of size at most four. Section~6 gives
the numbering and separate computational checks.

\newpage
\sect{1}{A disk built from two icosahedra}
Let $I$ be the icosahedron with two pentagons $A,B$ and two further vertices
$p,q$. Index each pentagon cyclically modulo five. Join $p$ to all of $A$,
$q$ to all of $B$, and each $A_i$ to $B_i$ and $B_{i-1}$. Form two disks as follows.
\begin{center}\small
\begin{tabular}{@{}cllcl@{}}\toprule
Disk & $A$ in cyclic order & $B$ in cyclic order & $q$ & Remove from $I$\\\midrule
$L$ & $6,11,16,20,19$ & $5,13,17,18,15$ & $14$ & $p$ and edge $6\ed11$\\
$D$ & $7,8,10,12,9$ & $25,24,23,22,21$ & $26$ & $p$\\\bottomrule
\end{tabular}
\end{center}
Deleting $p$ exposes the rim $A$. In $L$, removing $6\ed11$ replaces that rim edge
by $6\ed5\ed11$. Join the paths $(6,19,20,16,11)$ and $(7,9,12,10)$ by a
triangulated strip whose cross edges in order are
\[
 6\ed7,\quad 6\ed9,\quad 19\ed9,\quad 20\ed9,\quad
 20\ed12,\quad16\ed12,\quad11\ed12,\quad11\ed10 .
\]
\fig{.79}{disk}{1}{The disk $H$ has 22 vertices and $24+25+8=57$ edges. Heavy edges join $L$ on the left
to $D$ on the right. The six filled vertices form its boundary $M=(5,6,7,8,10,11)$.}

\medskip
\sect{2}{A restriction on induced forests in $H$}
Call the vertices of an induced forest selected. The forest \emph{separates} a set of marks if no component contains
two distinct marks. Marks need not all be selected.

\tagline{Disk lemma}
Every induced forest in $H$ has at most 11 vertices.
If an induced forest of order 11 separates $M$, it contains vertex $6$ or vertex $11$.

\sub{Counting cut edges in the icosahedron}
For $S\subseteq V(I)$ let $e(S)$ count the edges induced by $S$, and
let $j$ count the triangular faces wholly in $S$ or wholly in its complement.
Each remaining face contains two edges of the cut $\delta(S)$, and each cut
edge is counted twice. Since $I$ is 5-regular and has 20 faces,
\[
             5|S|-2e(S)=|\delta(S)|=20-j.
\]
Thus any seven vertices induce at least eight edges. Six vertices inducing
a forest have exactly five edges and $j=0$. They form a tree, and their
complement contains no facial triangle.

For $i\in\{16,19\}$, let $J_i$ be $L$ with $p$ restored and adjacent to
$6,11,20,i$. This is $I$ minus the two edges $6\ed11$ and $p\ed r$, where
$r$ is the other member of $\{16,19\}$. A seven-set loses at most one edge
unless it contains both deleted pairs. In that case it contains two faces
of $I$, namely $(p,6,11)$ and $(p,r,u)$, with $u=6$ for $r=19$ and $u=11$
for $r=16$. Then $j\ge2$, so the seven-set originally has at least nine
edges. In either case at least seven edges remain, excluding an induced forest
of order seven in $J_i$.

\newpage
Consequently $a(L),a(D)\le6$. Moreover $a(L-\{6,11\})\le5$, since six
vertices inducing a forest there would induce one in $I$ with the facial
triangle $(p,6,11)$ in the complement.

\sub{Why the two disks cannot both contribute six}
Suppose six vertices of $D$ are selected. They form a tree $T$. The omitted rim
vertices are independent, since $p$ is omitted and $j=0$ in the corresponding
icosahedron. Thus each rim edge has a selected endpoint. The edges $7\ed9$,
$10\ed12$ and $9\ed12$ ensure that $T$ has neighbors $6,11,20$ in $L$.
Through $9$ or $12$ it also has a neighbor $i\in\{19,16\}$.

Contract $T$ to $p$ in the selected forest. Parallel edges would require
a selected vertex outside $T$ with two neighbors in $T$, forming a cycle
with the path between them. All required edges from $p$ to selected
neighbors in $J_i$ are present, and the edges among selected vertices of $L$
agree. Removing surplus edges leaves the graph induced in $J_i$ by $p$
and those vertices. It is a forest, so at most five vertices of $L$ are
selected by the bound for $J_i$. Thus $a(H)\le11$.

\sub{The boundary condition}
Suppose eleven selected vertices separate $M$ and avoid $6,11$. Six must be
in $D$. Their tree contains at most one of $7,8,10$. The omitted rim vertices
form an independent set of size at most two, so they are precisely $7,10$.
Hence $8,9,12$ are selected and the triangle $(9,12,20)$ excludes $20$.
The five selected vertices in $L$ must separate $5,16,19$. A path from $16$
to $19$ closes a cycle through $12,9$, and a path from $5$ to either reaches
$8$ via the tree in $D$.

The available graph in $L$ is a wheel with hub $14$, rim $(5,13,17,18,15)$
and ears $16,19$ on edges $13\ed17,18\ed15$. With the hub selected, at most
two rim vertices occur. Thus both ears and two independent rim vertices occur.
The latter lie in different classes $\{5\},\{13,17\},\{18,15\}$, linking two
marks through the hub. Without the hub, choosing neither ear gives the rim cycle.
One ear forces omission of one endpoint of its base, leaving a rim path from
its other endpoint to $5$. Two ears force one rim vertex per class.
Two of the three are adjacent, again linking two marks.\qed

\medskip
\sect{3}{A connector with a pentagonal boundary}
Take $H$ and a copy $H'$ obtained by adding 30 to each label.
Join their boundary paths $(10,11)$ and $(36,35,41)$ by a second
triangulated strip with cross edges, in order,
\[
              10\ed36,\quad 11\ed36,\quad 11\ed35,\quad 11\ed41.
\]
The resulting disk $B$ has boundary $(6,7,8,10,36,37,38,40,41,11,5)$.
Add nonadjacent terminals $x,y$ by drawing fans to the indicated paths on that boundary.
\[
   x\colon\ (6,7,8,10,36,37) \qquad\qquad
   y\colon\ (6,5,11,41,40,38).
\]
The paths meet only at $6$. The disk $R$ has rim $(x,37,38,y,6)$, triangular inner
faces, 46 vertices and $2\cdot57+4+12=130$ edges. Call the 44 vertices of $B$ \emph{private}.

\fig{.82}{connector}{2}{The two hexagons stand for copies of Figure~1.
Add 30 to each label in the right copy. The four heavy edges join the disks.
The terminal labels $x,y$ correspond to $0,1$ in the local data.}

\newpage
\sub{Why the terminals must be joined}
\tagline{Connector lemma}
An induced forest in $R$ contains at most 22 private vertices.
If it contains 22 private vertices and both terminals, it contains
a path from $x$ to $y$ inside $R$.

The disk lemma gives the bound. Suppose eleven vertices of each disk and
both terminals are selected, with $x,y$ in different components \emph{within this copy of $R$}.

Each mark of $H$ sees a terminal. A selected path in $H$ between two marks
would close a cycle through a terminal or join $x,y$. Thus the forest
separates $M$. The disk lemma forces $6$ or $11$. Since $6$ would join $x,y$,
we have $11$ with $y$.

Outside $H'$, the connected sets $\{x\}$ and $\{y,11\}$ lie in distinct components.
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}\toprule
Boundary vertex of $H'$ & $35$ & $36$ & $37$ & $38$ & $40$ & $41$\\\midrule
Neighbors in $\{x\}$ & --- & $x$ & $x$ & --- & --- & ---\\
Neighbors in $\{y,11\}$ & $11$ & $11$ & --- & $y$ & $y$ & $y,11$\\\bottomrule
\end{tabular}
\end{center}
Vertex $35$ lies inside $B$ and sees only $11$ among these sets.
A selected path in $H'$ between distinct boundary vertices would join the sets or close
a cycle through one of them, even if both contacts have the same outside
endpoint. The disk lemma forces $36$ or $41$, giving the path $x,36,11,y$
or the triangle $(y,11,41)$. Both are impossible.\qed

\sub{An attaining example}
The two induced paths below have just one joining edge, $11\ed36$.
\[
\begin{gathered}
11\ed16\ed17\ed14\ed15\ed19\ed9\ed21\ed25\ed24\ed23,\\
36\ed49\ed48\ed44\ed43\ed46\ed42\ed52\ed51\ed55\ed54.
\end{gathered}
\]
They give an induced path on 22 private vertices, so $a(B)=22$.
Adding both terminals preserves the tree, since among these vertices $x$
sees only $36$ and $y$ sees only $11$.

\medskip
\sect{4}{Six copies and three poles}
Index the poles $0,1,2$ modulo three. Draw a triangle with each side
doubled and subdivide every edge once. Write $s(i,j)$ for the middle
vertex between $i$ and $i+1$, with $j=0$ on the inside and $j=1$ on the
outside. Join the twins $s(i,0)$ and $s(i,1)$ across their quadrilateral.

In each of the two remaining hexagons on the sphere, draw paths
$i,a_i,b_i,i+1$ beside the paths through $s(i,j)$, using fresh $a_i,b_i$
on each side $j$. This leaves three pentagons and a nonagon on each side.
In each nonagon add $b_{i-1}\ed a_i$ for all $i$ to cut off the pole corners.
Join the three $a$ vertices in a triangle to triangulate the remaining hexagon.

\fig{.76}{assembly}{3}{Left, the nonagon on a fixed side $j$. The suffix on $a,b$
is the pole index $i$. Right, the two copies between fixed poles $i$ and
$k=i+1$. The suffix on $a,b,s$ is now the side $j$. No edge joins two poles.}

\newpage
\sub{Filling the pentagons}
Fill each pentagon with a fresh $R$, matching
\[
               (x,37,38,y,6)\quad\longleftrightarrow\quad
               (i,a_i,b_i,i+1,s(i,j)).
\]
Reflect the disk as needed and identify each boundary edge once. Different
copies share only poles. Every edge of a copy has a private endpoint, so
no two copies share an edge.

The three twin edges and twelve nonagon diagonals each join private
vertices in different copies, so none belongs to a copy. The twin edges
use distinct pairs of $s$ vertices. On each side the three edges
$b_{i-1}\ed a_i$ have distinct $b$ endpoints, and the three edges
$a_i\ed a_{i+1}$ form a triangle. The two sides have disjoint sets of
private vertices. Thus all fifteen edges are distinct.

Each copy fills its pentagon with triangles, so the result is a simple sphere
triangulation $G$ with
\[
       |V(G)|=3+6\cdot44=267,\qquad |E(G)|=6\cdot130+15=795.
\]
Removing a point in a triangular face gives a plane embedding.

\sub{The exact induced forest order}
Let an induced forest select $t$ poles. Each selected pair of poles shares
two copies of $R$. If both copies contributed 22 private vertices, the
connector lemma applied inside each copy would give two internally disjoint
paths between those poles. Both paths have length at least two, so together
they form a cycle. Each selected pair therefore costs at least one private
vertex, and different pairs charge disjoint copies. The forest has order at most
\[
            6\cdot22+t-\binom{t}{2}
            =\begin{cases}
            132 & t=0\text{ or }3,\\
            133 & t=1\text{ or }2.
            \end{cases}
\]
For equality take pole $0$ and the two lists of Section~3 in every copy.
The six private paths avoid $6,37,38$, so no completion edge joins them.
Each path meets pole $0$ by at most one edge. The resulting induced forest has
$1+6\cdot22=133$ vertices. Hence $a(G)=133$.

\medskip
\sect{5}{Vertex connectivity}
We show that every triangle bounds a face and that there is no induced
four-cycle. In a disk we count only internal triangular faces.

\sub{Short cycles in the disks}
In the icosahedron the neighbors of each vertex induce a pentagon.
Each of the five vertices at distance two sees exactly two consecutive
vertices of that pentagon, and the opposite vertex sees none. These facts
follow from the two rings in Section~1 and exclude both nonfacial triangles
and induced four-cycles. Deleting $p$ preserves both properties. In $L$,
after deleting $p$, the vertices $6$ and $11$ have just one common
neighbor, $5$. Thus deleting $6\ed11$ cannot remove a chord of a four-cycle.

Both strips join induced paths. Each successive cross edge advances exactly
one endpoint by one step. Thus a triangle meeting both disks is a strip face. A four-cycle using two vertices in each disk cannot alternate,
since that would require cross edges in opposite orders along the paths.
Otherwise the two vertices on each path are consecutive. Between the two
cross edges of the cycle, the intervening cross edge of the strip is a chord.

\newpage
\sub{The three-to-one split and the terminal fans}
For a \emph{candidate induced four-cycle} with a three-to-one split, the lone
vertex must see two nonconsecutive vertices of the opposite path.
The only fans of three across the strips are $9$ seeing $(6,19,20)$,
$12$ seeing $(20,16,11)$ and, in the second strip, $11$ seeing $(36,35,41)$.
In $L$ the endpoints of the first two triples have just the middle
vertex as a common neighbor, $19$ and $16$, respectively. For the third
triple, the full neighborhoods inside $H'$ are
\[
 N_{H'}(36)=\{35,37,39,45,49\},\qquad
 N_{H'}(41)=\{35,40,42,43,46\}.
\]
Their intersection is $\{35\}$. The second strip makes $11$ another
common neighbor in $B$, but $11$ is already the lone vertex of the
cycle outside $H'$. In each case the edge from the lone vertex to the
middle vertex is a chord.

Both fan paths are induced in $B$. In path-edge order, the off-path
vertices seeing at least two path vertices are $(9,25,24,11,39)$ and
$(15,13,35,42,54)$
for $x$ and $y$, respectively. Each listed vertex sees precisely the two
ends of its corresponding edge on the path. Thus every triangle through a
terminal bounds a face.

Consider a four-cycle $t,u,w,v,t$ through just one terminal $t$. Both
$u$ and $v$ lie on its fan path. If $w$ lies on that path, $tw$ is a chord.
Otherwise the list for $t$ shows that $u,v$ are consecutive on the path,
so $uv$ is a chord. A four-cycle through both terminals would require
two common neighbors, whereas $N_R(x)\cap N_R(y)=\{6\}$.

For the rim $(x,37,38,y,6)$ the corresponding list of interior vertices
is $(36,55,40,5,7)$. In particular none sees two nonconsecutive rim vertices.

\sub{Short cycles after assembly}
Before filling the pentagons, each $s(i,j)$ sees only its two poles and
its twin. Its triangles are facial. The poles form its only nonadjacent
neighbor pair and have only the twins as common neighbors. Thus a four-cycle
through $s(i,j)$ has a chord. With all $s$ vertices removed the two sides
meet only at the poles. A cycle using both sides has length at least six
since a path between distinct poles in either side has length at least three.

Within one side remove the poles, then the $b$ vertices. The neighbor pairs
at removal are $(b_{i-1},a_i)$ and $(a_i,a_{i+1})$, respectively. Each
pair is adjacent and forms a facial triangle with the removed vertex.
The remaining $a$ triangle is facial too. Considering the earliest removed
vertex of a cycle excludes induced four-cycles and accounts for all triangles.

Each pentagon is induced. Filling it cannot create a triangle meeting both
its interior and exterior. A four-cycle meeting both has its two other vertices on the rim. The interior vertex sees a consecutive pair by the rim
check for $R$, giving a chord. This holds at every filling.

\sub{Excluding small vertex cuts}
Suppose $S$ is an inclusion-minimal vertex cut of size at most four.
Since $G$ is connected by construction, $S$ is nonempty. Each $v\in S$
sees every component of $G-S$, since restoring $v$ reconnects the graph.
Choose neighbors $r,s$ of $v$ in different components of $G-S$.

Consecutive neighbors in the link of $v$ are adjacent. Each open $r$--$s$
arc of this cyclic link must meet $S$, or it gives a path from $r$ to $s$ in
$G-S$. Choose $u,w\in S$, one on each arc. The two arcs between $u,w$
now contain $r$ and $s$, respectively. Thus $u,w$ are nonconsecutive in
the link and cannot be adjacent, since every triangle is facial.

Every member of $S$ therefore has two nonadjacent neighbors in $S$.
Both $u$ and $w$ need a neighbor besides $v$ in $S$. Since $|S|\le4$,
the same fourth vertex $z$ must be adjacent to both.
The only neighbors of $u$ in $S$ are now $v,z$, so $v,z$ are nonadjacent.
This yields the forbidden induced cycle $v,u,z,w,v$, proving the theorem.\qed

\newpage
\sect{6}{Reproducing the graph and the checks}
The proof in Sections~1--5 is self-contained. The accompanying files give
the labeled graph, an explicit forest and independent ways to check the result.

\sub{From local labels to the edge list}
Keep poles $0,1,2$. In the copy indexed by $(i,j)$ put $c=2i+j$, with
$i\in\{0,1,2\}$ and $j\in\{0,1\}$. Send $x$ to $i$ and $y$ to $i+1$ modulo
three. Map the private labels
\[
       5,\ldots,26,\quad 35,\ldots,56
       \qquad\text{in increasing order onto}\qquad
       3+44c,\ldots,46+44c .
\]
Use the identifications in Section~4 for the remaining fifteen edges.
The resulting edge list is \texttt{G267.edges}, with graph6 encoding
\texttt{G267.g6}. The set in \texttt{forest133.json} is the witness of
Section~4. Its three components have orders $22,22,89$.

\sub{Independent finite checks}
The verification directory contains Python and C++ programs and 22 Lean
sources for Lean~4.24.0. Build commands and expected outputs accompany the
files. The programs reconstruct the graph, check embeddings, test vertex
deletions and verify the forest bounds. For example, the C++ enumeration
finds no induced forest of order 12 in $H$. Among the $3648^2$ ordered pairs
of 11-vertex forests, exactly $12\,172$ extend with both terminals to a forest
in $R$. Every such extension joins the terminals.

The theorem \texttt{Cert.answer} in \texttt{Answer.lean} concerns a literal
list of 795 edges. It proves simplicity, connectivity after deletion of at most
four vertices, existence of a cycle in every set of at least 134 vertices and
existence of a 133-vertex induced forest. Its attaining set differs from the
one in Section~4. It also gives a triangular rotation system and an integer
drawing certificate. The comparison with the external graph files is separate.

\sub{From the drawing certificate to planarity}
The integer coordinates are distinct. Linear functionals strictly separate
nonincident edges at their endpoints, and likewise separate a vertex from
each edge not containing it. For two edges sharing an endpoint,
\texttt{Independent.incident\_separator} in \texttt{Incident.lean} gives a line
through that endpoint with the other endpoints in opposite open half-planes.
To pass to real segments, observe that a linear functional on a segment takes
the corresponding convex combinations of its endpoint values. Thus disjoint
edges stay disjoint and incident edges meet only at their common endpoint.
This last interpolation argument is written mathematics, outside the Lean proof.

\sub{Contributions}
Adam Taheri directed and coordinated the research. AI agents using OpenAI Codex
discovered the construction, developed the proof, wrote the verification
code and Lean proofs, performed the computational and independent checks,
and drafted the manuscript.

\sub{References}
\begingroup\small\raggedright
\bib{1}{M.~O. Albertson and D.~M. Berman. A conjecture on planar graphs.
In J.~A. Bondy and U.~S.~R. Murty (eds.), \emph{Graph Theory and Related Topics},
Academic Press, 1979, p.~357.}
\bib{2}{H. Jung. A $15/31$ counterexample family to the Albertson--Berman
conjecture. \arxiv{2608.17350v1}, Theorem~1.1, p.~2, and Section~7,
Question~2, p.~11.}
\bib{3}{M. Makarov. A counterexample to the Albertson--Berman conjecture
about induced forests in planar graphs. \arxiv{2608.13964v1}, Lemma~1 and Figure~1,
p.~3, and Theorem~1 and Figure~5, p.~13.}
\bib{4}{W. Cames van Batenburg, J. Goedgebeur and J. Jooken.
Counterexamples to the Albertson--Berman conjecture: minimum order, connectivity
and an improved ratio bound. \arxiv{2608.23260v1}, pp.~4--5,
Figure~4 and Theorems~3.1--3.2, p.~7, and Problem~5.2, p.~9.}
\bib{5}{H. Jung. A $15/31$ counterexample family to the Albertson--Berman
conjecture. \arxiv{2608.17350v2}, Theorem~3.1 and Section~3.1, pp.~5--6.}\par
\endgroup
\end{document}